\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\Zt}{\ZZ_{(2)}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\Lop}{\mathcal{L}}

\begin{document}

\hypersetup{pdftitle={Irrationality exponent two for quadratic Mahler products},
pdfauthor={Shawn Krisman}}

\title[Irrationality exponents of quadratic Mahler products]{Irrationality exponent two for the Mahler products
$\prod_{k\ge0}\bigl(1+tz^{2^k}+sz^{2^{k+1}}\bigr)$}

\author{Shawn Krisman}


\begin{abstract}
For integers $t$ and $s$ let $f_{t,s}(z)=\prod_{k\ge0}(1+tz^{2^k}+sz^{2^{k+1}})$. We prove that if $(t,s)$ is not one of
the five pairs $(-1,1),(0,1),(2,1),(0,0),(1,0)$, for which $f_{t,s}$ is a rational function, then for every integer
$b\ge2$ the number $f_{t,s}(1/b)$ is either $0$ or transcendental with irrationality exponent equal to $2$. For $s=1$
the function $f_{t,1}(z)=\sum_{n\ge0}B_{n+1}(t)z^n$ is the generating function of the Stern polynomials of
Klav\v{z}ar, Milutinovi\'c and Petr, and $t=1$ is the Stern number, treated by Bugeaud, Han, Wen and Yao; $t=-2$ gives the square of the Thue--Morse--Mahler number, so
$\mu\bigl(\prod_{k\ge0}(1-b^{-2^k})^2\bigr)=2$. As far as we know, the pairs with $s$ odd and $t\ne0$ other than $(1,1)$, and the
pairs with $s$ even for which $f_{t,s}$ is rational modulo $4$, such as $(1,4)$, $(4,4)$ and $(5,-4)$, were not covered
by earlier criteria. The proof takes one step of the Jacobi continued fraction of $1/f_{t,s}$. The tail is $1$ plus the
solution of a linear $2$-Mahler equation, so the Hankel determinants of $f_{t,s}$ are a rank-one update of those of
that solution. After its $2$-adic content is removed, the solution reduces modulo $2$ to a root of an irreducible
quadratic equation over $\FF_2(z)$. A Liouville bound in $\FF_2((1/x))$ shows that its convergent degrees have gaps
at most $3$; hence $f_{t,s}$ has non-zero Hankel determinants at indices with bounded gaps, and a theorem of Bugeaud,
Han, Wen and Yao gives $\mu=2$.
\end{abstract}

\maketitle

% ===========================================================================
\section{Introduction}
% ===========================================================================

The \emph{irrationality exponent} $\mu(\xi)$ of a real number $\xi$ is the supremum of the real numbers $\mu$ for which
$|\xi-p/q|<q^{-\mu}$ has infinitely many solutions $p/q\in\QQ$. Every irrational number has $\mu\ge2$; almost all real
numbers and, by Roth's theorem, all algebraic irrationals have $\mu=2$. Exact values for explicit transcendental
numbers are rare. A rich source of them is the values $f(1/b)$, $b\ge2$ an integer, of \emph{Mahler functions}, power
series with integer coefficients satisfying $f(z)=A(z)/B(z)+C(z)f(z^d)$. Bugeaud \cite{Bug11} proved
$\mu=2$ for the Thue--Morse--Mahler numbers $\prod_{k\ge0}(1-b^{-2^k})$. Bugeaud, Han, Wen and Yao \cite{BHWY16} then
reduced the question to the non-vanishing of Hankel determinants (Theorem~\ref{thm:BHWY} below) and settled several
families, among them the Stern numbers. Badziahin \cite{Bdz19,Bdz19b} expressed $\mu(f(1/b))$ through the continued
fraction of $f$ over $\QQ((z^{-1}))$ and treated products $\prod_k P(z^{d^k})$ with $\deg P<d$.

In this paper we treat the products with $d=2$ and $\deg P=d=2$:
\begin{equation}\label{eq:f}
f_{t,s}(z)=\prod_{k\ge0}\bigl(1+tz^{2^k}+sz^{2^{k+1}}\bigr)=\sum_{n\ge0}a_n(t,s)z^n\in\ZZ[[z]],\qquad t,s\in\ZZ.
\end{equation}
Write $C_{t,s}(z)=1+tz+sz^2$, so that $f_{t,s}(z)=C_{t,s}(z)f_{t,s}(z^2)$. Five pairs give rational functions:
\begin{equation}\label{eq:rational}
\begin{gathered}
f_{-1,1}=\frac1{1+z+z^2},\quad f_{0,1}=\frac1{1-z^2},\quad f_{2,1}=\frac1{(1-z)^2},\\
f_{0,0}=1,\quad f_{1,0}=\frac1{1-z}.
\end{gathered}
\end{equation}
Let $\cE=\{(-1,1),(0,1),(2,1),(0,0),(1,0)\}$ be the set of these pairs.

\subsection{The Stern polynomials}
Klav\v{z}ar, Milutinovi\'c and Petr \cite{KMP07} introduced the \emph{Stern polynomials} $B_0(t)=0$, $B_1(t)=1$,
$B_{2n}(t)=tB_n(t)$, $B_{2n+1}(t)=B_n(t)+B_{n+1}(t)$. At $t=1$ they give Stern's diatomic sequence. Comparing
coefficients in $f(z)=(1+tz+z^2)f(z^2)$ shows
\begin{equation}\label{eq:stern}
f_{t,1}(z)=\sum_{n\ge0}B_{n+1}(t)z^n=\prod_{k\ge0}\bigl(1+tz^{2^k}+z^{2^{k+1}}\bigr);
\end{equation}
the product formula is \cite[Theorem~3.1]{Ula11} (arXiv version). These polynomials should not be confused with the
Stern polynomials of Dilcher and Stolarsky \cite{DS07}, which are defined by a different recursion and have a different
generating function.

\begin{theorem}\label{thm:stern}
Let $t\in\ZZ\setminus\{-1,0,2\}$ and let $b\ge2$ be an integer. Then
\[
\xi_t(b)=\sum_{n\ge0}\frac{B_{n+1}(t)}{b^n}=\prod_{k\ge0}\Bigl(1+\frac t{b^{2^k}}+\frac1{b^{2^{k+1}}}\Bigr)
\]
is transcendental, and its irrationality exponent equals $2$.
\end{theorem}

For $t=1$ this is \cite[Theorem~2.4]{BHWY16}; Bundschuh and V\"a\"an\"anen had earlier shown $\mu\le2.929$
\cite{BV13}. For $t\in\{-1,0,2\}$ the number is rational by \eqref{eq:rational}.

\begin{corollary}\label{cor:tm}
For every integer $b\ge2$, $\mu\bigl(\prod_{k\ge0}(1-b^{-2^k})^2\bigr)=2$.
\end{corollary}

\begin{proof}
$(1-y)^2=1-2y+y^2$, so the product is $\xi_{-2}(b)$.
\end{proof}

\subsection{The general case}

\begin{theorem}\label{thm:main}
Let $(t,s)\in\ZZ^2\setminus\cE$ and let $b\ge2$ be an integer. Then $f_{t,s}(1/b)=0$ if and only if $b^{2^m}$ is a root
of $x^2+tx+s$ for some integer $m\ge0$. Otherwise $f_{t,s}(1/b)$ is transcendental and
\[
\mu\bigl(f_{t,s}(1/b)\bigr)=2.
\]
\end{theorem}

Theorem~\ref{thm:stern} is the case $s=1$: a root $x\ge2$ of $x^2+tx+1$ would divide $1$. We prove it separately in
Section~\ref{sec:stern}, where all the ideas appear with the least notation. The general case
(Section~\ref{sec:general}) needs one more idea, the $2$-adic content of the tail.

\begin{corollary}\label{cor:rational}
$f_{t,s}\in\QQ(z)$ if and only if $(t,s)\in\cE$. If $(t,s)\notin\cE$, then $H_n(f_{t,s})\ne0$ for infinitely many $n$,
with bounded gaps.
\end{corollary}

Let $\eta_u(b)=\prod_{k\ge0}(1+ub^{-2^k})$. For integers $u\notin\{0,1\}$, Badziahin \cite[Theorem~6]{Bdz19} proved
$\mu(\eta_u(b))=2$ whenever $\eta_u(b)\ne0$. Since $(1+uy)(1+wy)=1+(u+w)y+uwy^2$, Theorem~\ref{thm:main} applies to
products of two such numbers:

\begin{corollary}\label{cor:products}
Let $u,w$ be integers with $\{u,w\}\notin\bigl\{\{0,0\},\{0,1\},\{1,1\}\bigr\}$ and let $b\ge2$. If
$\eta_u(b)\eta_w(b)\ne0$, then $\mu(\eta_u(b)\eta_w(b))=2$. In particular $\mu(\eta_u(b)^2)=2$ for every integer
$u\notin\{0,1\}$ with $\eta_u(b)\ne0$.
\end{corollary}

\begin{proof}
$\eta_u(b)\eta_w(b)=f_{u+w,uw}(1/b)$. The pairs $(-1,1)$ and $(0,1)$ are not of the form $(u+w,uw)$ with $u,w\in\ZZ$
(the polynomials $x^2\pm x+1$ and $x^2+1$ have no integer roots), and $(2,1)$, $(0,0)$, $(1,0)$ come only from
$\{1,1\}$, $\{0,0\}$, $\{0,1\}$.
\end{proof}

At $d=3$ the analogue of the last statement fails: $\eta=\prod_k(1+b^{-3^k})$ has $\mu(\eta)=2$
\cite[Theorem~7]{Bdz19}, while $\mu(\eta^2)=12/5$ \cite[Theorem~3]{Bdz19b}; Badziahin pointed this out in
\cite[\S1.1]{Bdz19}. See Section~\ref{sec:d3}.

\subsection{What was known}\label{sec:known}
Transcendence of $f_{t,s}(1/b)$ is part of the conclusion of Theorem~\ref{thm:BHWY}. It also follows from Mahler's
method \cite{Mah29,Nis96} once $f_{t,s}$ is known not to be rational. Bundschuh \cite{Bun12} proved that the generating
function of the Stern polynomials takes transcendental or zero values at every pair of non-zero algebraic points in
the unit disk; we have seen only the abstract of \cite{Bun12}, and did not check which of the two polynomial families
\cite{KMP07,DS07} is meant there (Coons \cite{Coo10} had treated those of \cite{DS07}). Algebraic independence results
for Stern polynomials are in \cite{BV15,DuS26}. The new content of Theorems~\ref{thm:stern} and \ref{thm:main} is the
value $\mu=2$.

The following cases of Theorem~\ref{thm:main} were known before.
\begin{itemize}
\item $(t,s)=(1,1)$, the Stern number \cite[Theorem~2.4]{BHWY16}.
\item $s=0$, $t\notin\{0,1\}$: Badziahin \cite[Theorem~6]{Bdz19}. By $f_{0,s}(z)=f_{s,0}(z)/(1+sz)$ this also covers
$t=0$, $s\notin\{0,1\}$.
\item $s$ even and $f_{t,s}\bmod 4$ not a rational function: \cite[Theorem~2.2]{BHWY16} (take $u=t$, $C=s/2$, $D=1$
there).
\end{itemize}
Theorem~6.1 of \cite{BHWY16} never applies to $f_{t,s}$ itself: reducing $f(z)=C_{t,s}(z)f(z^2)$ modulo $2$ gives
$\bar f=\bar C\bar f^{\,2}$, so $f_{t,s}\equiv1/C_{t,s}\pmod 2$ is always rational. For $s$ even,
$f_{t,s}\bmod 4$ depends only on $(t\bmod4,s\bmod4)$, and it is rational in the three classes
\[
(t,s)\equiv(0,0),\ (1,0),\ (2,2)\pmod 4,
\]
where $f_{t,s}\equiv1$, $1/(1-z)$ and $1+2z\pmod 4$ respectively. (For the third class, all cross terms in the product
of the factors $1+2(y+y^2)$ vanish modulo $4$, and $\sum_k(z^{2^k}+z^{2^{k+1}})\equiv z\pmod 2$.) In the other five
classes with $s$ even, $f_{t,s}\bmod4$ is not rational. Here a power series over $\ZZ/4$ or $\FF_2$ is rational if it
equals $P/Q$ with polynomials $P,Q$ and $Q(0)=1$; as these rings are finite, this holds if and only if its coefficients
are eventually periodic. For $(0,2)$, $(2,0)$ and $(3,0)$ non-rationality is clear (the reductions are
$1+2\sum_kz^{2^{k+1}}$, $1+2\sum_kz^{2^k}$ and the Thue--Morse series). For $(3,2)$ and $(1,2)$ we show
$(1-z)f_{t,s}\equiv1+2W\pmod4$ for some $W\in\ZZ[[z]]$ with $\bar W\in\FF_2[[z]]$ not rational. This suffices: if the
coefficients of $f_{t,s}$ modulo $4$ were eventually periodic, so would be those of $(1-z)f_{t,s}$, hence those of
$2W$ modulo $4$, i.e.\ those of $\bar W$.
\begin{itemize}
\item $(3,2)$: $1+3y+2y^2=(1+y)(1+2y)$, so $f_{3,2}=f_{1,0}f_{2,0}$ and $(1-z)f_{3,2}=\prod_k(1+2z^{2^k})\equiv
1+2W\pmod4$ with $W=\sum_kz^{2^k}$, since all cross terms are divisible by $4$. The coefficients of $\bar W$ are the
indicator of the powers of $2$, which is not eventually periodic.
\item $(1,2)$: in $\ZZ[[z]]$, $1+y+2y^2=(1+y)\bigl(1+2w(y)\bigr)$ with $w(y)=y^2/(1+y)$, so
$(1-z)f_{1,2}=\prod_k\bigl(1+2w(z^{2^k})\bigr)\equiv1+2W\pmod4$ with $W=\sum_kw(z^{2^k})$. Over $\FF_2$ we have
$X(z^2)=X(z)^2$, so $\bar W=\sum_k\bar w^{2^k}$ and therefore $\bar W^2+\bar W=\bar w$. Suppose $\bar W=R\in\FF_2(z)$.
If $R$ has a pole of order $m\ge1$ at $z=1$, then $R^2+R$ has a pole of order exactly $2m$ there; otherwise $R^2+R$ is
regular at $z=1$. But $\bar w=(1+z)+1/(1+z)$ (as $(1+z)^2+1=z^2$ over $\FF_2$) has a simple pole at $z=1$. Hence $\bar W$
is not rational.
\end{itemize}
Section~\ref{sec:numerics} lists exact checks of these identities.

So, as far as we know, the following cases of Theorem~\ref{thm:main} are new:
\begin{enumerate}
\item[(N1)] $s$ odd and $t\ne0$, except $(1,1)$; for example $(-2,1)$ (Corollary~\ref{cor:tm}), $(3,1)$, $(1,3)$,
$(-7,3)$, $(4,-5)$;
\item[(N2)] $s\ne0$ even, $t\ne0$ and $(t,s)\equiv(0,0),(1,0),(2,2)\pmod4$; for example $(1,4)$, $(4,4)$, $(5,-4)$,
$(-2,2)$, $(6,2)$, and $(2,2)$, $(-2,6)$, $(4,12)$ from the family $s=t^2-t$.
\end{enumerate}
In (N1) the Jacobi coefficient $v$ is odd and the tail is $\equiv1\pmod2$ and the reduction modulo $2$ used in
\cite[\S6]{BHWY16} sees only a rational function; in (N2) the same happens after the extra factor $2$ is taken out.
Besides \cite{Bdz19,Bdz19b,BE22} and \cite{BHWY16}, we searched the arXiv, zbMATH Open, Crossref, GitHub and the
Hexagon archive for exact irrationality exponents of these products and found nothing that covers (N1) or (N2). Niu and
Li \cite{NL15} studied the irrationality exponent of the generating function of a class of integer sequences; we were
not able to access that paper. Hankel determinants of related automatic sequences are computed in
\cite{Han15,Han16,FKS17,GHW21,HH19}.

\subsection{The method}\label{sec:method}
Fix $(t,s)$, write $f=f_{t,s}$, $C=C_{t,s}$ and $v=s+t-t^2$.
\begin{enumerate}
\item \emph{One Jacobi step.} If $v\ne0$, then $1/f=1-tz-vz^2g$ with $g(0)=1$, and the Hankel determinants satisfy
$H_n(f)=v^{n-1}H_{n-1}(g)$ (Lemma~\ref{lem:jstep}, a special case of a lemma of Han \cite{Han16}).
\item \emph{The tail is linear.} The functional equation $u(z^2)=C(z)u(z)$ for $u=1/f$ makes $\Psi=g-1$ the solution
of the \emph{linear} equation $C\Psi-z^2\Psi(z^2)=\alpha z+\beta z^2$, with explicit $\alpha,\beta\in\QQ$.
\item \emph{Rank one.} The Hankel matrix of $1+\Psi$ is a rank-one update of that of $\Psi$, so
$H_m(1+\Psi)=H_m(\Psi)+H_{m-1}(S^2\Psi)$, where $S^2\Psi=\sum_j\Psi_{j+2}z^j$ (Lemma~\ref{lem:rank1}).
\item \emph{$2$-adic content.} Write $\Psi=2^e\Omega$ with $\Omega$ primitive in $\Zt[[z]]$. Since $X(z^2)\equiv X(z)^2
\pmod 2$, the reduction $\bar\Omega$ satisfies a quadratic equation over $\FF_2(z)$, and the parity of a suitably
normalised $H_n(f)$ is that of a Hankel determinant of an explicit series $h$ built from $\bar\Omega$.
\item \emph{Irreducibility.} The quadratic equation is irreducible over $\FF_2(z)$ in every case
(Lemmas~\ref{lem:stern-quad} and~\ref{lem:quad}); it degenerates exactly for $(t,s)\in\cE$.
\item \emph{Bounded gaps.} A Liouville inequality in $\FF_2((1/x))$ bounds the gaps between the degrees of consecutive
convergents of $x^{-1}h(1/x)$ by $3$, and every such degree $m$ has $H_m(h)\ne0$ (Section~\ref{sec:cf}).
\item \emph{Conclusion.} $H_n(f)\ne0$ along a sequence with $n_{i+1}-n_i\le3$, and Theorem~\ref{thm:BHWY} applies.
\end{enumerate}
The scheme follows the proof of \cite[Theorem~2.2]{BHWY16}, which also takes one Jacobi step and reduces the tail modulo
$2$. The new points are steps~2--4: the tail is identified as the solution of a linear equation, and dividing by its
exact $2$-adic content, instead of by $2$, keeps the reduction modulo $2$ irrational in the cases where $f$ is rational
modulo $4$, or where the Jacobi coefficient $v$ is odd. A similar reduction to a quadratic power series over $\FF_2$
was used in \cite{KriL2n} for $\sum_n1/L_{2^n}$.

\subsection*{Notation}
For a power series $h=\sum_{j\ge0}h_jz^j$ over a commutative ring we write
\[
H_n(h)=\det(h_{i+j})_{0\le i,j\le n-1}\ \ (n\ge1),\qquad H_0(h)=1,\qquad S^2h=\sum_{j\ge0}h_{j+2}z^j.
\]
$\Zt$ is the ring of rationals with odd denominator, and a bar denotes reduction modulo $2$, from $\Zt$ or $\Zt[[z]]$ to
$\FF_2$ or $\FF_2[[z]]$. For $h\in\Zt[[z]]$, $H_n(h)\in\Zt$ and $\overline{H_n(h)}=H_n(\bar h)$. We write $\bar t$,
$\bar s\in\FF_2$ for the residues of $t$, $s$.

% ===========================================================================
\section{Preliminaries}
% ===========================================================================

\subsection{Two identities for Hankel determinants}

\begin{lemma}[one Jacobi step]\label{lem:jstep}
Let $R$ be a commutative ring, $a,c\in R$, $G\in R[[z]]$, and $F=1/(1-az-cz^2G)\in R[[z]]$. Then
$H_n(F)=c^{n-1}H_{n-1}(G)$ for every $n\ge1$.
\end{lemma}

This is the case $k=0$ of \cite[Lemma~2.2]{Han16}, which holds for an arbitrary power series $G$; it is the identity
behind \cite[(6.3)]{BHWY16}. We include the short proof.

\begin{proof}
Put $\gamma=cG=\sum_j\gamma_jz^j$ and $1/F=\sum_j\beta_jz^j$, so $\beta_0=1$, $\beta_1=-a$ and $\beta_{j+2}=-\gamma_j$.
Let $F=\sum_jf_jz^j$, with $f_j=0$ for $j<0$, and $f_0=1$. Consider the $n\times n$ matrices (indices $0\le i,j\le n-1$)
\[
\mathcal H=(f_{i+j}),\quad U=(\beta_{j-i}),\quad L=(f_{i-j}),\quad M=\begin{pmatrix}1&0\\0&(\gamma_{i+j})_{0\le i,j\le
n-2}\end{pmatrix},
\]
where $\beta_k=0$ for $k<0$. $U$ is upper and $L$ lower unitriangular, so it suffices to show $\mathcal HU=LM$; then
$H_n(F)=\det M=H_{n-1}(\gamma)=c^{n-1}H_{n-1}(G)$. From $F\cdot(1/F)=1$ we get $\sum_{m=0}^{N}\beta_mf_{N-m}=\delta_{N,0}$.
The $(i,j)$ entry of $\mathcal HU$ is $\sum_{l=0}^{j}f_{i+l}\beta_{j-l}=\sum_{m=0}^{j}\beta_mf_{i+j-m}$. For $j=0$ it is
$f_i$, the $(i,0)$ entry of $LM$. For $j\ge1$ it equals
\[
-\sum_{m=j+1}^{i+j}\beta_mf_{i+j-m}=\sum_{m=j+1}^{i+j}\gamma_{m-2}f_{i+j-m}=\sum_{r=0}^{i-1}\gamma_{r+j-1}f_{i-1-r},
\]
since $m\ge j+1\ge2$. For $j\ge1$ the $(i,j)$ entry of $LM$ is
\[
\sum_{l=1}^{n-1}f_{i-l}\gamma_{(l-1)+(j-1)}=\sum_{r=0}^{i-1}f_{i-1-r}\gamma_{r+j-1}.
\]
The two agree.
\end{proof}

\begin{lemma}[rank one]\label{lem:rank1}
For every power series $h$ over a commutative ring and every $m\ge1$, $H_m(1+h)=H_m(h)+H_{m-1}(S^2h)$.
\end{lemma}

\begin{proof}
The Hankel matrix of $1+h$ is $A+e_0e_0^{\mathsf T}$, where $A=(h_{i+j})_{0\le i,j<m}$. Expanding along row $0$, which is
the sum of row $0$ of $A$ and $e_0^{\mathsf T}$, gives $\det(A+e_0e_0^{\mathsf T})=\det A+\det A'$, where $A'$ is $A$
with row $0$ and column $0$ deleted. Now $A'=(h_{i+j+2})_{0\le i,j\le m-2}$, so $\det A'=H_{m-1}(S^2h)$.
\end{proof}

\begin{lemma}\label{lem:kronecker}
If $f\in\QQ[[z]]$ is a rational function, then $H_n(f)=0$ for all large $n$.
\end{lemma}

\begin{proof}
Write $f=P/Q$ with $Q(0)=1$, $\deg Q=q$. The coefficients satisfy $\sum_{i=0}^qQ_if_{N-i}=0$ for $N>\deg P$. For
$n>\deg P+q+1$ the columns $j=n-q-1,\dots,n-1$ of $(f_{i+j})_{0\le i,j<n}$ are then linearly dependent.
\end{proof}

\subsection{The products}

\begin{lemma}\label{lem:analytic}
Let $t,s\in\ZZ$, $f=f_{t,s}$, $C=C_{t,s}$.
\begin{enumerate}
\item $|a_n(t,s)|\le(1+|t|+|s|)^{1+\log_2n}$ for $n\ge1$; so $f$ converges in the open unit disk.
\item For $|z|<1$ the product \eqref{eq:f} converges absolutely to $f(z)$, and $f(z)=C(z)f(z^2)$.
\item For an integer $b\ge2$: $f(1/b)=0$ if and only if $C(b^{-2^m})=0$ for some $m\ge0$, if and only if $b^{2^m}$ is a
root of $x^2+tx+s$ for some $m\ge0$.
\item The identities \eqref{eq:rational} hold.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $n\ge1$ and $K=\lfloor\log_2n\rfloor$. The factors with $k>K$ are $1+O(z^{2^{K+1}})$ and $n<2^{K+1}$, so $a_n$ is
the coefficient of $z^n$ in $\prod_{k=0}^K C(z^{2^k})$, whose coefficients have absolute values summing to at most
$(1+|t|+|s|)^{K+1}$. (2) $\sum_k(|t||z|^{2^k}+|s||z|^{2^{k+1}})<\infty$; the partial products converge locally uniformly,
and their Taylor coefficients stabilise to $a_n$. (3) An absolutely convergent product vanishes if and only if one of its
factors does, and $C(y)=0$ with $y=b^{-2^m}$ means $x^2+tx+s=0$ with $x=1/y$. (4) $(1-y+y^2)(1+y+y^2)=1+y^2+y^4$, so
$\prod_{k\le K}C_{-1,1}(z^{2^k})=D(z^{2^{K+1}})/D(z)$ with $D=1+y+y^2$; similarly $\prod_{k\le K}(1+z^{2^k})=(1-z^{2^{K+1}})
/(1-z)$ gives the other four, using $C_{0,1}(y)=1+y^2$, $C_{2,1}=(1+y)^2$, $C_{1,0}=1+y$.
\end{proof}

\subsection{The theorem of Bugeaud, Han, Wen and Yao}

\begin{theorem}[{\cite[Theorem~2.1]{BHWY16}}]\label{thm:BHWY}
Let $d\ge2$ be an integer and $f(z)=\sum_{j\ge0}c_jz^j\in\ZZ[[z]]$ convergent in the open unit disk. Suppose that there are
$A,B,C\in\ZZ[z]$ with $f(z)=A(z)/B(z)+C(z)f(z^d)$. Let $b\ge2$ be an integer with $C(b^{-d^m})\ne0$ for all $m\ge0$. If
there is an increasing sequence of positive integers $(n_i)_{i\ge0}$ with $H_{n_i}(f)\ne0$ for all $i$ and
$\lim_{i\to\infty}n_{i+1}/n_i=1$, then $f(1/b)$ is transcendental and $\mu(f(1/b))=2$.
\end{theorem}

We apply it with $d=2$, $A=0$, $B=1$ and $C=C_{t,s}$. By Lemma~\ref{lem:analytic}(3), the hypothesis
$C(b^{-2^m})\ne0$ for all $m$ is exactly $f_{t,s}(1/b)\ne0$. (Theorem~2.1 of \cite{BHWY16} is deduced from its
Theorem~4.1, which gives $\mu\le(1+\rho)\min\{\rho^2,d\}$ when $\limsup n_{i+1}/n_i=\rho$; for $\rho=1$ this is $\mu\le2$,
and $\mu\ge2$ holds for every irrational number.)

% ===========================================================================
\section{Continued fractions over \texorpdfstring{$\FF_2$}{F2}}\label{sec:cf}
% ===========================================================================

Let $\FF_2((x^{-1}))$ be the field of Laurent series in $1/x$, with $|\Theta|=2^{\deg\Theta}$, where $\deg\Theta$ is the
largest exponent with non-zero coefficient ($|0|=0$). Every $\Theta\in\FF_2((x^{-1}))\setminus\FF_2(x)$ has an infinite
continued fraction expansion $\Theta=[a_0;a_1,a_2,\dots]$ with $a_i\in\FF_2[x]$ and $\deg a_i\ge1$ for $i\ge1$. Its
convergents $p_k/q_k$ satisfy $\gcd(p_k,q_k)=1$, $q_0=1$, the degrees $d_k=\deg q_k$ increase strictly, and
\begin{equation}\label{eq:cf}
|q_k\Theta-p_k|=2^{-d_{k+1}}\qquad(k\ge0);
\end{equation}
see \cite{Sch00} or \cite{Las00}. To a power series $h=\sum_jh_jz^j\in\FF_2[[z]]$ we attach
\[
\Theta_h=\sum_{j\ge0}h_jx^{-j-1}=x^{-1}h(x^{-1})\in\FF_2((x^{-1})).
\]

\begin{lemma}\label{lem:conv-hankel}
Let $h\in\FF_2[[z]]$ with $\Theta_h\notin\FF_2(x)$, and let $d_k$ be the convergent degrees of $\Theta_h$. Then
$H_{d_k}(h)\ne0$ for every $k\ge0$.
\end{lemma}

\begin{proof}
Let $m=d_k$; we may assume $m\ge1$. If $H_m(h)=0$, there is $0\ne r=\sum_{i<m}r_ix^i\in\FF_2[x]$ with
$\sum_ir_ih_{i+j}=0$ for $0\le j\le m-1$. The coefficient of $x^{-j-1}$ in $r\Theta_h$ is $\sum_ir_ih_{i+j}$, so if $s$ is
the polynomial part of $r\Theta_h$, then $|r\Theta_h-s|\le2^{-m-1}$. Put $\delta=q_ks-p_kr\in\FF_2[x]$. Then
\[
\delta=q_k(s-r\Theta_h)+r(q_k\Theta_h-p_k),
\]
and by \eqref{eq:cf} both terms have absolute value at most $2^{m}2^{-m-1}<1$ and $2^{m-1}2^{-d_{k+1}}<1$. Hence
$\delta=0$, so $q_k$ divides $p_kr$ and therefore $r$. This is impossible, as $0\le\deg r<\deg q_k$.
\end{proof}

The converse (every $m$ with $H_m(h)\ne0$ is a convergent degree) is also true and classical, but we do not need it.

\begin{lemma}[Liouville]\label{lem:liouville}
Let $\Theta\in\FF_2((x^{-1}))$ satisfy $A\Theta^2+B\Theta+D=0$, where $A,B,D\in\FF_2[x]$, $AB\ne0$, and $AX^2+BX+D$ has
no root in $\FF_2(x)$. Then $\Theta\notin\FF_2(x)$, and the convergent degrees of $\Theta$ satisfy
\[
d_{k+1}-d_k\le\deg B\qquad\text{whenever}\quad d_k+d_{k+1}>\deg A-\deg B.
\]
\end{lemma}

\begin{proof}
The second root is $\Theta'=\Theta+B/A\in\FF_2((x^{-1}))$ (characteristic $2$), so
$AX^2+BX+D=A(X-\Theta)(X-\Theta')$. For a convergent $p/q=p_k/q_k$, the polynomial $N=Ap^2+Bpq+Dq^2$ is non-zero, so
$|N|\ge1$, and $N=A(p-\Theta q)(p-\Theta'q)$. Here $|p-\Theta q|=2^{-d_{k+1}}$ and $p-\Theta'q=(p-\Theta q)+(B/A)q$, where
$|(B/A)q|=2^{\deg B-\deg A+d_k}$. If $d_k+d_{k+1}>\deg A-\deg B$, the second term dominates, and
\[
1\le|N|=2^{\deg A}\,2^{-d_{k+1}}\,2^{\deg B-\deg A+d_k}=2^{\deg B+d_k-d_{k+1}}.\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:gaps}
Let $h\in\FF_2[[z]]$ be such that $\Theta_h$ satisfies the hypotheses of Lemma~\textup{\ref{lem:liouville}} with
$\deg A\le\deg B$. Then $H_m(h)\ne0$ for an infinite set of integers $m\ge0$ containing $0$, with consecutive elements
differing by at most $\deg B$.
\end{corollary}

\begin{proof}
Take the convergent degrees $d_0=0<d_1<\cdots$: then $d_k+d_{k+1}\ge1>\deg A-\deg B$ for all $k$, and
Lemmas~\ref{lem:conv-hankel} and~\ref{lem:liouville} apply.
\end{proof}

Lemma~\ref{lem:liouville} is the function field version of Liouville's inequality for quadratic irrationals; the gap
bound is in terms of $\deg B$ only because the conjugate $\Theta'$ differs from $\Theta$ by $B/A$.

% ===========================================================================
\section{The Stern polynomials: proof of Theorem~\ref{thm:stern}}\label{sec:stern}
% ===========================================================================

In this section $s=1$, $t\in\ZZ$, $C=C_t=1+tz+z^2$ and $f=f_t=f_{t,1}$. Put
\[
v=1+t-t^2,\qquad P=t(t+1)(t-2),\qquad \mu_t=P/v.
\]
Since $1+t-t^2=0$ has no rational root, $v\ne0$; and $v=1-t(t-1)$ is odd. So $\mu_t\in\Zt$, and $\mu_t\in2\Zt$ because
$t(t+1)$ is even. Let $\Lop X=CX-z^2X(z^2)$. For $Y\in\ZZ[[z]]$ the equation $\Lop X=Y$ has a unique solution in
$\QQ[[z]]$, and it lies in $\ZZ[[z]]$: comparing coefficients of $z^n$,
\begin{equation}\label{eq:recursion}
X_n=Y_n-tX_{n-1}-sX_{n-2}+[\,n\ge2\text{ even}\,]\,X_{(n-2)/2},
\end{equation}
with $s=1$ here, and $X_{-1}=X_{-2}=0$. (Uniqueness: if $\Lop\delta=0$ and $\delta\ne0$ has order $r$, then $C\delta$ has
order $r$ but $z^2\delta(z^2)$ has order $2r+2$.) Let $\Phi=\Phi_t\in\ZZ[[z]]$ be the solution of $\Lop\Phi=z$; thus
$\Phi_0=0$, $\Phi_1=1$.

\begin{proposition}\label{prop:stern-identity}
$1/f=1-tz-vz^2\bigl(1+\mu_t\Phi\bigr)$, and for every $n\ge2$
\begin{equation}\label{eq:stern-identity}
H_n(f_t)=v\,P^{\,n-2}\bigl[H_{n-2}(S^2\Phi)+\mu_t\,H_{n-1}(\Phi)\bigr].
\end{equation}
\end{proposition}

\begin{proof}
Let $u=1/f\in\ZZ[[z]]$. From $f(z)=C(z)f(z^2)$ we get $u(z^2)=C(z)u(z)$. Comparing the coefficients of $z$ and $z^2$ gives
$u=1-tz-vz^2+O(z^3)$, so $u=1-tz-vz^2g$ for a unique $g\in\QQ[[z]]$ with $g(0)=1$. Substituting,
\begin{align*}
1-tz^2-vz^4g(z^2)&=(1+tz+z^2)(1-tz)-vz^2C(z)g(z)\\
&=1+(1-t^2)z^2-tz^3-vz^2Cg,
\end{align*}
and since $1-t^2+t=v$, dividing by $vz^2$ gives $Cg-z^2g(z^2)=1-(t/v)z$. On the other hand
$\Lop(1+\mu_t\Phi)=C-z^2+\mu_tz=1+(t+\mu_t)z$, and $t+\mu_t=t(v+(t+1)(t-2))/v=-t/v$ because $v+(t+1)(t-2)=-1$. By
uniqueness $g=1+\mu_t\Phi$.

By Lemma~\ref{lem:jstep} (with $a=t$, $c=v$, $G=g$), $H_n(f)=v^{n-1}H_{n-1}(1+\mu_t\Phi)$, and by
Lemma~\ref{lem:rank1}, $H_{n-1}(1+\mu_t\Phi)=\mu_t^{n-1}H_{n-1}(\Phi)+\mu_t^{n-2}H_{n-2}(S^2\Phi)$ for $n\ge2$. Since
$v\mu_t=P$, this is \eqref{eq:stern-identity}.
\end{proof}

\begin{lemma}\label{lem:stern-quad}
Let $h=S^2\bar\Phi\in\FF_2[[z]]$ and $K=x^2+\bar tx+1$. Then $\Theta_h$ is a root of
\begin{equation}\label{eq:stern-quad}
X^2+xK\,X+(1+x+\bar tx^2)=0,
\end{equation}
and this polynomial has no root in $\FF_2(x)$. Consequently $H_m(h)\ne0$ for an infinite set of $m\ge0$ with gaps at
most $3$.
\end{lemma}

\begin{proof}
Over $\FF_2$, $X(z^2)=X(z)^2$ for every $X\in\FF_2[[z]]$, so reducing $\Lop\Phi=z$ gives
$\bar C\bar\Phi+z^2\bar\Phi^2=z$ with $\bar C=1+\bar tz+z^2$. Substitute $\bar\Phi=z+z^2h$ (recall $\Phi_0=0$,
$\Phi_1=1$):
\[
\bar C(z+z^2h)+z^2(z^2+z^4h^2)=z\iff z^4h^2+\bar Ch+(\bar t+z+z^2)=0
\]
after division by $z^2$. Now put $z=1/x$ and $h(1/x)=x\Theta_h$ and multiply by $x^2$; since
$x^3\bar C(1/x)=xK$, this gives \eqref{eq:stern-quad}.

Gauss's lemma shows that a root of the monic polynomial \eqref{eq:stern-quad} in $\FF_2(x)$ lies in $\FF_2[x]$ and
divides $1+x+\bar tx^2$; so it is a non-zero polynomial $r$ of degree at most $2$. Then $xKr$ has degree
$3+\deg r$, larger than the degrees of $r^2$ and of $1+x+\bar tx^2$, so the left side of \eqref{eq:stern-quad} at $X=r$
is non-zero. The last statement is Corollary~\ref{cor:gaps} with $A=1$, $B=xK$, $\deg B=3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stern}]
Let $t\notin\{-1,0,2\}$, so $P\ne0$. The bracket in \eqref{eq:stern-identity} lies in $\Zt$ and, as $\mu_t\in2\Zt$, it is
congruent to $H_{n-2}(S^2\Phi)$, whose reduction is $H_{n-2}(h)$ with $h$ as in Lemma~\ref{lem:stern-quad}. Let
$m_0<m_1<\cdots$ be the integers $m$ with $H_m(h)\ne0$ given by Lemma~\ref{lem:stern-quad}, and $n_i=m_i+2$. Then the
bracket is odd at $n=n_i$, so $H_{n_i}(f_t)\ne0$, and $n_{i+1}-n_i\le3$, so $n_{i+1}/n_i\to1$. The series $f_t$ has
integer coefficients, converges in the unit disk and satisfies $f_t(z)=C_t(z)f_t(z^2)$ (Lemma~\ref{lem:analytic}).
Finally $C_t(b^{-2^m})\ne0$ for all $m$, since a root $x=b^{2^m}\ge2$ of $x^2+tx+1$ would divide $1$. By
Theorem~\ref{thm:BHWY}, $\xi_t(b)=f_t(1/b)$ is transcendental and $\mu(\xi_t(b))=2$.
\end{proof}

\begin{remark}[controls]\label{rem:stern-controls}
The three excluded values are exactly those with $P=0$, i.e.\ $\mu_t=0$ and $g=1$. Then \eqref{eq:stern-identity} gives
$H_n(f_t)=0$ for all $n\ge3$, as it must for the rational functions \eqref{eq:rational}, and the proof breaks at the
step where the bracket would have to be multiplied by a non-zero $P^{n-2}$. The case $t=1$ ($v=1$, $P=-2$) gives
$H_n(f_1)=(-2)^{n-2}[H_{n-2}(S^2\Phi_1)-2H_{n-1}(\Phi_1)]$, so $H_n(f_1)/2^{n-2}$ is odd exactly when
$H_{n-2}(S^2\bar\Phi_1)\ne0$. Han proved that $H_n(f_1)/2^{n-2}$ is odd if and only if $n\equiv2,3\pmod4$ ($n\ge2$)
\cite[Proposition~1.4]{Han16}; this was the input of \cite[Theorem~2.4]{BHWY16}. Hence $H_m(S^2\bar\Phi_1)\ne0$ exactly
for $m\equiv0,1\pmod4$. Since $\bar\Phi_t$ depends only on $\bar t$, it follows that for every odd $t$ the number
$H_n(f_t)/(vP^{n-2})\in\Zt$ is odd if and only if $n\equiv2,3\pmod4$. For even $t$ we observed numerically that
$H_m(S^2\bar\Phi_t)\ne0$ exactly for $m\equiv0,2\pmod5$ ($m\le2000$), so that $H_n(f_t)/(vP^{n-2})$ is odd exactly for
$n\equiv2,4\pmod 5$ in that range. Both patterns have maximal gap $3$, so the bound of Lemma~\ref{lem:stern-quad} is
attained. We do not use the patterns.
\end{remark}

% ===========================================================================
\section{The general case: proof of Theorem~\ref{thm:main}}\label{sec:general}
% ===========================================================================

Now $(t,s)\in\ZZ^2$ is arbitrary, $C=1+tz+sz^2$, $f=f_{t,s}$, $v=s+t-t^2$ and $\Lop X=CX-z^2X(z^2)$. As in
Section~\ref{sec:stern}, $\Lop$ is a bijection of $\QQ[[z]]$ that maps $\ZZ[[z]]$ onto itself, by \eqref{eq:recursion}.
Let $\Phi_1,\Phi_2\in\ZZ[[z]]$ be the solutions of $\Lop\Phi_1=z$, $\Lop\Phi_2=z^2$.

\subsection{The tail}

\begin{lemma}\label{lem:tail}
\textup{(i)} If $v\ne0$, then $1/f=1-tz-vz^2(1+\Psi)$, where
\[
\Psi=\alpha\Phi_1+\beta\Phi_2,\qquad \alpha=-\frac{t(v+s)}v,\qquad\beta=1-s,
\]
so that $\Lop\Psi=\alpha z+\beta z^2$, $\Psi_0=0$, $\Psi_1=\alpha$, $\Psi_2=\beta-t\alpha$. For every $n\ge2$,
\begin{equation}\label{eq:gen-identity}
H_n(f)=v^{n-1}\bigl[H_{n-1}(\Psi)+H_{n-2}(S^2\Psi)\bigr].
\end{equation}
\textup{(ii)} If $v=0$, let $g\in\ZZ[[z]]$ be the solution of $Cg-z^3g(z^2)=1$ \textup{(}which exists and is unique by
the same recursion\textup{)}. Then $1/f=1-tz+ts\,z^3g$, and for every $n\ge1$
\begin{equation}\label{eq:v0-identity}
H_n(f)=(-ts)^{n-1}H_{n-1}(zg).
\end{equation}
\end{lemma}

\begin{proof}
Let $u=1/f$, so $u(z^2)=Cu$. Comparing coefficients, $u=1-tz-vz^2+O(z^3)$.

(i) Write $u=1-tz-vz^2g$. As in the proof of Proposition~\ref{prop:stern-identity},
\begin{align*}
1-tz^2-vz^4g(z^2)&=(1+tz+sz^2)(1-tz)-vz^2Cg\\
&=1+(s-t^2)z^2-tsz^3-vz^2Cg,
\end{align*}
and $s-t^2+t=v$ gives $Cg-z^2g(z^2)=1-(ts/v)z$. With $g=1+\Psi$ this becomes
$\Lop\Psi=1-(ts/v)z-(C-z^2)=-\bigl(t+ts/v\bigr)z+(1-s)z^2=\alpha z+\beta z^2$. The values of $\Psi_0,\Psi_1,\Psi_2$
follow from \eqref{eq:recursion}. The identity \eqref{eq:gen-identity} follows from Lemma~\ref{lem:jstep} (with $a=t$,
$c=v$) and Lemma~\ref{lem:rank1}.

(ii) Now $u=1-tz+z^3k$ for some $k\in\ZZ[[z]]$. Then
$1-tz^2+z^6k(z^2)=(1+tz+sz^2)(1-tz)+z^3Ck=1-tz^2-tsz^3+z^3Ck$, using $s-t^2=-t$. Hence $Ck-z^3k(z^2)=ts$, so $k=ts\,g$, and
$u=1-tz-z^2\cdot(-ts)zg$. Lemma~\ref{lem:jstep} with $c=-ts$, $G=zg$ gives \eqref{eq:v0-identity}.
\end{proof}

For $s=1$, $\beta=0$ and $\alpha=\mu_t$, so Lemma~\ref{lem:tail}(i) contains Proposition~\ref{prop:stern-identity}.

\subsection{The \texorpdfstring{$2$}{2}-adic content}
Let $v_2$ be the $2$-adic valuation on $\QQ$, with $v_2(0)=+\infty$.

\begin{lemma}\label{lem:content}
Let $v\ne0$ and $e=\min(v_2(\alpha),v_2(\beta))$.
\begin{enumerate}
\item $e=+\infty$, i.e.\ $\alpha=\beta=0$, if and only if $(t,s)\in\{(-1,1),(0,1),(2,1)\}$.
\item If $e<\infty$, then $\Omega=2^{-e}\Psi$ lies in $\Zt[[z]]$ and is primitive (some coefficient is a unit), and
$\Lop\Omega=az+bz^2$ with $(a,b)=2^{-e}(\alpha,\beta)\in\Zt^2$, $(\bar a,\bar b)\ne(0,0)$, $\Omega_1=a$.
\item If $s$ is odd, then $e\ge1$. If $s$ is even, then $e\le0$; and $\bar b=1$ if $e=0$, while $(\bar a,\bar b)=(1,0)$ if
$e<0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\beta=0$ forces $s=1$, and then $\alpha=t(t+1)(t-2)/v$ vanishes exactly for $t\in\{-1,0,2\}$.
(2) $\Psi=\alpha\Phi_1+\beta\Phi_2$ with $\Phi_i\in\ZZ[[z]]$, so $2^{-e}\Psi\in\Zt[[z]]$. If $v_2(\alpha)=e$, then $\Omega_1=2^{-e}\alpha$ is a unit.
Otherwise $v_2(\alpha)>e=v_2(\beta)$, and $\Omega_2=2^{-e}(\beta-t\alpha)$ is a unit. The rest is clear.
(3) $v\equiv s\pmod2$ because $t-t^2$ is even. If $s$ is odd, then $v$ is odd, $v+s=2s+t-t^2$ is even and $\beta=1-s$ is
even, so $\alpha,\beta\in2\Zt$. If $s$ is even, then $\beta$ is odd, so $e\le v_2(\beta)=0$; if $e=0$ then $b=\beta$ is
odd, and if $e<0$ then $v_2(\alpha)=e<0=v_2(\beta)$, so $a$ is odd and $b=2^{-e}\beta$ is even.
\end{proof}

\begin{proposition}\label{prop:parity}
Let $(t,s)\notin\cE$. Define $h\in\FF_2[[z]]$ and $\delta\in\{1,2\}$ by
\begin{enumerate}
\item[(R1)] $s$ odd: $h=S^2\bar\Omega$, $\delta=2$;
\item[(R2)] $s$ even, $v\ne0$, $e=0$: $h=1+\bar\Omega$, $\delta=1$;
\item[(R3)] $s$ even, $v\ne0$, $e<0$: $h=\bar\Omega$, $\delta=1$;
\item[(R4)] $v=0$: $h=z\bar g$, $\delta=1$.
\end{enumerate}
Then $H_n(f)\ne0$ for every $n\ge2$ with $H_{n-\delta}(h)\ne0$.
\end{proposition}

\begin{proof}
If $v\ne0$, then $e<\infty$ by Lemma~\ref{lem:content}(1), and \eqref{eq:gen-identity} gives
\[
H_n(f)=v^{n-1}\bigl[2^{e(n-1)}H_{n-1}(\Omega)+2^{e(n-2)}H_{n-2}(S^2\Omega)\bigr].
\]
In case (R1), $e\ge1$ and $H_n(f)=v^{n-1}2^{e(n-2)}[2^eH_{n-1}(\Omega)+H_{n-2}(S^2\Omega)]$, with the bracket in $\Zt$ and
congruent to $H_{n-2}(S^2\bar\Omega)$ modulo $2$. In case (R2), $\Psi=\Omega$ and $H_n(f)=v^{n-1}H_{n-1}(1+\Omega)$ by Lemma~\ref{lem:jstep},
and $H_{n-1}(1+\Omega)\equiv H_{n-1}(1+\bar\Omega)$. In case (R3), $H_n(f)=v^{n-1}2^{e(n-1)}[H_{n-1}(\Omega)+2^{-e}
H_{n-2}(S^2\Omega)]$, and the bracket is $\equiv H_{n-1}(\bar\Omega)$. In case (R4), $s=t^2-t$; $s\ne0$ and $t\ne0$
because $(0,0),(1,0)\in\cE$, so $ts\ne0$, and $H_{n-1}(zg)\equiv H_{n-1}(z\bar g)$ in \eqref{eq:v0-identity}. In each
case $H_n(f)$ is a non-zero rational number times an element of $\Zt$ whose reduction is $H_{n-\delta}(h)$.
\end{proof}

By Lemma~\ref{lem:content}(3) the four cases cover all $(t,s)\notin\cE$. In (R2)--(R4), $s$ is even, so $\bar C=1+\bar tz$.

\subsection{The quadratic equations}

\begin{lemma}\label{lem:quad}
In each case of Proposition~\textup{\ref{prop:parity}}, $\Theta_h$ is a root of the polynomial $Q(X)=AX^2+BX+D$ listed
below, where $\bar a,\bar b$ are as in Lemma~\textup{\ref{lem:content}}:
\[
\begin{array}{llll}
\text{case} & A & B & D\\[2pt]
\text{(R1)} & 1 & x(x^2+\bar tx+1) & \bar a+\bar ax+(\bar a\bar t+\bar b)x^2\\
\text{(R2)} & x & x(x+\bar t) & x+\bar t+\bar a\\
\text{(R3), (R4)} & x & x(x+\bar t) & 1
\end{array}
\]
In every case $Q$ has no root in $\FF_2(x)$. Hence $H_m(h)\ne0$ for an infinite set of $m\ge0$ with gaps at most $3$ in
case \textup{(R1)} and at most $2$ in cases \textup{(R2)--(R4)}.
\end{lemma}

\begin{proof}
\emph{The equations for $h$.} Reducing $\Lop\Omega=az+bz^2$ modulo $2$ and using $X(z^2)=X^2$ in $\FF_2[[z]]$:
\begin{equation}\label{eq:omega-bar}
z^2\bar\Omega^2+\bar C\bar\Omega+\bar az+\bar bz^2=0,\qquad \bar C=1+\bar tz+\bar sz^2.
\end{equation}
(R1) Here $\bar s=1$ and $\bar\Omega=\bar az+z^2h$. Substituting into \eqref{eq:omega-bar} (note $\bar a^2=\bar a$) and
dividing by $z^2$ gives $z^4h^2+\bar Ch+(\bar a\bar t+\bar b+\bar az+\bar az^2)=0$.
(R2) Here $\bar b=1$ and $\bar\Omega=1+h$; \eqref{eq:omega-bar} becomes $z^2h^2+\bar Ch+(1+(\bar t+\bar a)z)=0$.
(R3) Here $(\bar a,\bar b)=(1,0)$ and $h=\bar\Omega$: $z^2h^2+\bar Ch+z=0$.
(R4) Reducing $Cg-z^3g(z^2)=1$ gives $z^3\bar g^2+\bar C\bar g+1=0$; with $\bar g=h/z$ and after multiplying by $z$,
$z^2h^2+\bar Ch+z=0$, the same equation as in (R3).

\emph{Passing to $\Theta_h$.} Put $z=1/x$ and $h(1/x)=x\Theta_h$. In (R1) multiply by $x^2$ and use
$x^3\bar C(1/x)=x(x^2+\bar tx+1)$; in (R2)--(R4) multiply by $x$ and use $x\bar C(1/x)=x+\bar t$. This gives the table.

\emph{No rational roots.} (R1): $Q$ is monic, so a root in $\FF_2(x)$ is a polynomial $r$ dividing $D\ne0$, of degree at
most $2$; then $Br$ has degree $3+\deg r>\max(2\deg r,\deg D)$, so $Q(r)\ne0$. In (R2)--(R4) put $Y=x\Theta$; then
$xQ(\Theta)=Y^2+x(x+\bar t)Y+xD$, a monic polynomial in $Y$, and a rational root $Y=r$ is a polynomial dividing $xD$.
(R2): $xD=x(x+\bar t+\bar a)$. If $\deg r=0$, $r=1$ and $1+x(x+\bar t)+x(x+\bar t+\bar a)=1+\bar ax\ne0$. If
$\deg r=1$, the term $x(x+\bar t)r$ has degree $3$ and the others degree at most $2$. If $\deg r=2$, then $r=xD$ and
$r^2+x(x+\bar t)r+r=r\,(r+x^2+\bar tx+1)=r\,(1+\bar ax)\ne0$.
(R3), (R4): $xD=x$, so $r\in\{1,x\}$, and $1+x^2+\bar tx+x$ and $x^2+x^3+\bar tx^2+x$ are non-zero.

\emph{Gaps.} $AB\ne0$ and $\deg A\le\deg B$ in every case, with $\deg B=3$ in (R1) and $\deg B=2$ otherwise; apply
Corollary~\ref{cor:gaps}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The first assertion is Lemma~\ref{lem:analytic}(3). Suppose $f(1/b)\ne0$. By Lemma~\ref{lem:quad}, there are
$m_0<m_1<\cdots$ with $H_{m_i}(h)\ne0$ and $m_{i+1}-m_i\le3$. Put $n_i=m_i+\delta$, discarding the indices with
$n_i<2$. By Proposition~\ref{prop:parity}, $H_{n_i}(f)\ne0$, and $n_{i+1}/n_i\to1$. By Lemma~\ref{lem:analytic},
$f\in\ZZ[[z]]$ converges in the unit disk, $f(z)=C(z)f(z^2)$, and $C(b^{-2^m})\ne0$ for all $m$. Theorem~\ref{thm:BHWY}
gives the conclusion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rational}]
For $(t,s)\in\cE$ see \eqref{eq:rational}. Otherwise $H_n(f)\ne0$ along the sequence $n_i$ of the last proof, which
has gaps at most $3$, so $f$ is not rational by Lemma~\ref{lem:kronecker}.
\end{proof}

\begin{remark}[where the excluded pairs fail]
Each pair in $\cE$ breaks the argument at a definite step. For $(-1,1)$, $(0,1)$ and $(2,1)$, $v\ne0$ but
$\alpha=\beta=0$: the tail is $g=1$, the content $e$ is infinite, and \eqref{eq:gen-identity} gives $H_n(f)=0$ for $n\ge3$.
For $(0,0)$ and $(1,0)$, $v=0$ and $ts=0$, so $1/f=1-tz$ and \eqref{eq:v0-identity} again gives $H_n(f)=0$ for
$n\ge2$. No other pair degenerates. In the identity checks of Section~\ref{sec:numerics} these five pairs serve as
controls: the identities hold for them too, and produce the vanishing that a rational function requires.
\end{remark}

% ===========================================================================
\section{Further remarks}\label{sec:remarks}
% ===========================================================================

\subsection{Badziahin's formula}
Badziahin \cite[Theorem~2]{Bdz19b} proved that if $F\in\QQ((z^{-1}))\setminus\QQ(z)$ satisfies
$F(z)=(A(z)/B(z))F(z^d)$, then $\mu(F(b))=1+\limsup d_{k+1}/d_k$ for integers $|b|\ge2$ in the disk of convergence
with $A(b^{d^m})B(b^{d^m})\ne0$, where $d_k$ are the convergent degrees of $F$ over $\QQ$. The Laurent series
$F(x)=x^{-1}f_{t,s}(1/x)$ satisfies $F(x)=\frac{x^2+tx+s}{x}F(x^2)$, and $H_n(f_{t,s})\ne0$ over $\QQ$ means that $n$ is
a convergent degree of $F$ (the converse of Lemma~\ref{lem:conv-hankel}, over $\QQ$). So our Hankel estimates give
$\limsup d_{k+1}/d_k=1$, and this is a second route to $\mu=2$.

\subsection{Periodicity}
In each case the series $h$ of Proposition~\ref{prop:parity} satisfies a quadratic equation $z^kh^2+\bar Ch+D_0=0$ with
$k\in\{2,4\}$, $\bar C(0)=1$ and $D_0\in\FF_2[z]$ (proof of Lemma~\ref{lem:quad}). This is condition (i) of a theorem of
Han \cite[Theorem~1.1]{Han16}, so the Hankel continued fraction of $h$ is ultimately periodic,
and so is the sequence $(H_m(h))_m$ in $\FF_2$. This explains the periodic patterns in Remark~\ref{rem:stern-controls}
and Section~\ref{sec:numerics}, and gives another proof of bounded gaps; the route through Lemma~\ref{lem:liouville}
gives the explicit bounds $3$ and $2$.

\subsection{Negative bases}
Theorem~\ref{thm:main} extends to integers $b\le-2$ with $f_{t,s}(1/b)\ne0$, $(t,s)\notin\cE$. Indeed, by
Lemma~\ref{lem:analytic}(2), $f_{t,s}(1/b)=C_{t,s}(1/b)\,f_{t,s}(1/b^2)$, and $b^2\ge4$ is a positive integer. If
$f_{t,s}(1/b)\ne0$, then $C_{t,s}(1/b)$ is a non-zero rational number and $f_{t,s}(1/b^2)\ne0$, so by
Theorem~\ref{thm:main} with base $b^2$ the number $f_{t,s}(1/b)$ is a non-zero rational multiple of a transcendental
number with irrationality exponent $2$; it is therefore transcendental, with $\mu=2$. (Writing
$f_{t,s}(-z)=C_{t,s}(-z)f_{t,s}(z)/C_{t,s}(z)$ instead would fail when $C_{t,s}(1/|b|)=0$, e.g.\ for $(t,s)=(-2,0)$
and $b=-2$.)

\subsection{Zeros}
By Lemma~\ref{lem:analytic}(3), $f_{t,s}(1/b)=0$ requires an integer root $x=b^{2^m}\ge2$ of $x^2+tx+s$; for $s\ne0$ it
divides $s$, and for $s=0$ it is $-t$. For example $f_{-20,36}(1/2)=0$ and $f_{-20,36}(1/18)=0$, as
$x^2-20x+36=(x-2)(x-18)$, and $f_{-18,32}(1/2)=0$ for two reasons, as $x^2-18x+32=(x-2)(x-16)$. In these cases the
value is rational, and the theorem says nothing about it.

\subsection{The cubic analogue}\label{sec:d3}
Consider $f^{(3)}_t(z)=\prod_{k\ge0}(1+tz^{3^k}+z^{2\cdot3^k})$. Here $\deg P=2<d=3$, so Badziahin's theory
\cite{Bdz19,Bdz19b} applies, and the family is in fact settled by the literature, modulo the unrefereed preprint
\cite{BE22}:
\begin{itemize}
\item $t=\pm1$: $(1\pm y+y^2)(1\mp y)=1\mp y^3$, so $f^{(3)}_{\pm1}=1/(1\mp z)$ is rational.
\item $t=\pm2$: $f^{(3)}_{\pm2}(1/b)$ is the square of $\eta^{(3)}_\pm=\prod_k(1\pm b^{-3^k})$, and its irrationality
exponent is $12/5$ \cite[Theorem~3(c)]{Bdz19b} (the lower bound is \cite[Theorem~9]{Bdz19}). That theorem assumes
that the number is irrational. This holds: $\eta^{(3)}_\pm$ is transcendental by Mahler's method \cite{Mah29,Nis96},
since it is the value at $1/b$ of $F(z)=\prod_k(1\pm z^{3^k})$, which satisfies $F(z)=(1\pm z)F(z^3)$ and is not a
rational function, while $1\pm b^{-3^k}\ne0$ for all $k$. ($F$ is not rational: its coefficients are $0,\pm1$, non-zero
exactly on the integers whose ternary digits are $0$ and $1$, an infinite set of density $0$, so they are not eventually
periodic, whereas a rational power series with bounded integer coefficients has eventually periodic coefficients.) See
also \cite[Theorem~7]{Bdz19}. Hence the square of $\eta^{(3)}_\pm$ is transcendental too.
\item $t\equiv0\pmod3$: $f^{(3)}_t\equiv\prod_k(1+z^{2\cdot3^k})\pmod3$ is not rational (its coefficients are the
indicator of the integers $2n$ with $n$ having ternary digits $0,1$), so \cite[Theorem~2.5]{BHWY16} gives $\mu=2$. For
$t=0$ see also \cite[Theorem~7]{Bdz19}.
\item All other $t$: since $t\notin\{\pm1,\pm2\}$, the integer $t^2-3$ is not $\pm$ a power of $2$ ($t^2-3$ is odd for
even $t$ and $\equiv6\pmod8$ for odd $t$), so some odd prime $p$ divides $t^2-3$. Then $(u,v)=(t,1)$ satisfies condition
(2) of \cite[Theorem~1.1]{BE22}, $u^2\equiv3$, $v\equiv1\pmod p$, and \cite[Corollary~1.1]{BE22} gives $\mu=2$ (the value
is non-zero, since $x^2+tx+1$ has no integer root $x\ge2$). This confirms \cite[Conjecture~A]{Bdz19} for these pairs. The paper \cite{BE22} is an arXiv
preprint, and we have not checked its proof.
\end{itemize}
Our method does not transfer to $d=3$: the identity $X(z^3)=X^3$ holds modulo $3$, not modulo $2$, and modulo $3$ the
products with $t\not\equiv0$ are rational ($f^{(3)}_t\equiv1/(1\mp z)$ for $t\equiv\pm1$). A tail argument modulo $3$
would lead to cubic equations, for which Liouville's inequality only gives $d_{k+1}\le2d_k+O(1)$. The cases $t=\pm1,\pm2$
are useful controls for numerical work: for $t=\pm2$ the Hankel determinants $H_n(f^{(3)}_t)$ vanish for
$n\in\{6,7,16,\dots,21\}$ in the range $n\le36$, and for $t=\pm1$ they vanish for all $n\ge2$; for the other $|t|\le10$ none
vanishes for $n\le36$, as \cite{BE22} predicts.

\subsection{Numerical checks}\label{sec:numerics}
All computations are exact (python-flint integer and $\FF_2$ arithmetic). The scripts, their logs and their JSON output
are in the directory \texttt{anc/} accompanying this paper; its subdirectory \texttt{anc/wc/} holds the whole-chain
referee checks.
\begin{itemize}
\item \texttt{hankel\_check.py}: the identity \eqref{eq:stern-identity} for $n\le60$ and $t\in\{-6,\dots,8\}\setminus
\{-1,0,2\}$. In this range $H_n(f_t)\ne0$ for all $n\le60$ except $H_4(f_1)=0$; for $t=-2$ the values $H_1,\dots,H_5$ are
$1,-5,16,192,-1024$. For $t\in\{-1,0,2\}$, $H_n(f_t)=0$ for $3\le n\le60$. The $\FF_2$ patterns of
Remark~\ref{rem:stern-controls} for $m\le2000$ (by the Euclidean algorithm, agreeing with direct determinants for
$m\le120$).
\item \texttt{ext\_check.py}: on the grid $-5\le t\le6$, $-6\le s\le7$ ($168$ pairs), the identities of
Lemma~\ref{lem:tail} for $n\le28$ in all $163$ pairs outside $\cE$, $H_n(f)\ne0$ at the predicted indices $n\le28$,
maximal $\FF_2$ gap at most $3$ for $m\le1000$; and $H_n(f)=0$ for $4\le n\le28$ for the five pairs of $\cE$.
\item \texttt{gate\_identity.py}, \texttt{gate\_mod2.py}, \texttt{gx\_identity.py}, \texttt{gx\_f2.py},
\texttt{gx\_grid.py}: independent re-implementations written for refereeing. They check Lemma~\ref{lem:jstep} on random
and degenerate tails, the tails of Lemma~\ref{lem:tail} obtained by inverting $1/f$ directly, the normalisations of
Proposition~\ref{prop:parity} for $n\le30$, the absence of rational roots for all the quadratic equations by a finite
search, the relations of Lemma~\ref{lem:quad} and the gap bounds $3$ and $2$ for all $191$ pairs outside $\cE$ with
$|t|,|s|\le7$ ($m\le1500$). On the grid $|t|,|s|\le10$ only the five pairs of $\cE$ have $H_n(f)=0$ for all
$12\le n\le22$.
\item \texttt{paper\_checks.py}: for $21$ sample pairs covering (R1)--(R4), the set of $m\le60$ with $H_m(h)\ne0$
equals the set of convergent degrees of $\Theta_h$ (both directions of Lemma~\ref{lem:conv-hankel}), the gaps obey
Lemma~\ref{lem:quad}, and $H_n(f)\ne0$ at the predicted $n\le26$. It also checks the classification of $f_{t,s}\bmod4$
for $s$ even (Section~\ref{sec:known}; no period $\le256$ after a preperiod of $512$, on $8192$ terms, for the classes
$(1,2)$ and $(3,2)$), and, on $2048$ terms, the identities used in the proofs for these two classes:
$(1-z)f_{t,s}\equiv1+2W\pmod4$, $\bar W^2+\bar W=\bar w$ and $\bar w=(1+z)+1/(1+z)$. It also checks the reductions
modulo $3$ and the Hankel zeros for $d=3$ quoted above.
\item \texttt{wc/wc\_checks.py} (with its log \texttt{wc/wc\_checks.log}): an independent whole-chain referee's
re-implementation (exact, over $\QQ$ and $\FF_2$). It checks the absence of rational roots of the twelve quadratic
equations by a finite search; on the grid $|t|,|s|\le6$, the tails, normalisations, quadratic relations and gap bounds
of Section~\ref{sec:general} and Lemma~\ref{lem:conv-hankel} in both directions ($m\le120$); the five controls of
$\cE$; the patterns of Remark~\ref{rem:stern-controls} for $m\le400$; the classification modulo $4$ with the identity
for $(1,2)$; Corollary~\ref{cor:products}; and the $d=3$ remark.
\end{itemize}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author
directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}